\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.08in,top=1.02in,bottom=1.06in,headheight=15pt,headsep=15pt,footskip=31pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,xcolor,fancyhdr}
\definecolor{ink}{HTML}{172E3D}
\definecolor{accent}{HTML}{155E67}
\definecolor{slate}{HTML}{445C69}
\usepackage[colorlinks=true,linkcolor=accent,urlcolor=accent,citecolor=accent]{hyperref}
\hypersetup{pdftitle={A sharp rainbow selection theorem for three families of squares},pdfauthor={Joshua Wicoff},pdfsubject={Exact rainbow independent set number for three families of axis-parallel squares}}
\fancypagestyle{first}{\fancyhead{}}

\newcommand{\sect}[2]{\par\addvspace{9pt}{\raggedright\large\bfseries\color{ink}#1\quad #2\par}\nobreak}
\newcommand{\lead}[1]{\textbf{\color{ink}#1.}\enspace}
\newcommand{\fin}{\unskip\nobreak\hfill\(\square\)}

\newcommand{\refitem}[1]{\par\hangindent=1.8em\hangafter=1\makebox[1.8em][l]{[#1]}\ignorespaces}
\begin{document}\thispagestyle{first}
\begingroup\centering
{\LARGE\bfseries\color{ink}A sharp rainbow selection theorem\\[2pt]for three families of squares\par}
\vspace{3pt}{\large Joshua Wicoff\par}
{\small Independent Researcher\quad$\cdot$\quad\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\quad$\cdot$\quad\href{https://joshuawicoff.com/contact/}{Contact}\par}
\endgroup
\begingroup\small\lead{Abstract}From each of three families of five axis-parallel squares, one can choose one square so that the three chosen squares have pairwise disjoint interiors, provided the squares in each family have pairwise disjoint interiors. Four squares per family do not suffice. Thus \(\mathrm{RISN}(1,3)=5\). The proof fixes a smallest square and uses its corner contacts to constrain the positions of the squares that miss it.\par\endgroup
\sect{1}{The selection problem}

The rainbow independent set number \(\mathrm{RISN}(1,3)\) of Elkind, Segal-Halevi and Suksompong [1] is the least \(k\) such that, given three families of \(k\) axis-parallel squares, one may select one square per family with pairwise disjoint interiors. Within each family interiors are required to be pairwise disjoint. This is the square, three-family instance of their Question 5.5. Their bounds give \(4 \le  \mathrm{RISN}(1,3) \le  7\).

\lead{Theorem}The exact value is \(\mathrm{RISN}(1,3) = 5\). Side lengths may differ, and contact along edges or at points is allowed.

\lead{Why four do not suffice}We use the geometry of Henry's two-color configuration [2] with different colors for the two small stacks. Take four squares in \(A\) with common \(y\) interval [0,10] and respective \(x\) intervals [0,10], [10,20], [30,40], [40,50]. For \(j = 0,1,2,3\) put \(J_j = [2j+1,2j+3]\). Use the four squares \([9,11] \times  J_j\) in \(B\) and \([39,41] \times  J_j\) in \(C\). Each family has disjoint interiors. Every choice from \(B\) meets the interiors of the first two squares in \(A\), and every choice from \(C\) meets those of the last two.

\begin{center}
\begingroup\setlength{\unitlength}{5.6pt}
\begin{picture}(50,11)(0,-.5)
\color{ink}\put(0,0){\framebox(10,10){}}\put(10,0){\framebox(10,10){}}
\put(30,0){\framebox(10,10){}}\put(40,0){\framebox(10,10){}}
\color{accent}\linethickness{1.1pt}\multiput(9,1)(0,2){4}{\framebox(2,2){}}
\color[HTML]{AD502C}\multiput(39,1)(0,2){4}{\framebox(2,2){}}
\color{ink}\put(4,5){\makebox(0,0){\(A_1\)}}\put(16,5){\makebox(0,0){\(A_2\)}}\put(34,5){\makebox(0,0){\(A_3\)}}\put(46,5){\makebox(0,0){\(A_4\)}}
\end{picture}\endgroup\par
{\small Each small square straddles the common side of one large pair.}
\end{center}

\lead{A strict drawing}Take three indexed families \(A,B,C\), each of five axis-parallel squares of arbitrary positive side lengths, with pairwise disjoint interiors within each family. Assume failure of a rainbow choice of three with disjoint interiors. Meeting means positive-area overlap, so contact alone counts as a miss. Use interior intervals throughout. Width and height of each square are equal. Spanning an interval means extending strictly beyond both ends. Two squares are \(x\)-separated when their \(x\) intervals are disjoint, and similarly in \(y\). The initial reduction to strict coordinates uses the finite set of labeled meetings. Shrink all sides by a sufficiently small positive common amount, keeping sides positive and every positive overlap intact. A nonmeeting had at least one weak separating inequality, now strict. Smaller generic changes can then select any tied shortest square and separate all endpoint coincidences. No premise on ratios of side lengths or exclusion of containment is needed.

Let \(S\) be shortest, in \(A\), of side \(s\). Write \(a\) for any of the other four members of \(A\), and \(b,c\) for members of \(B_0,C_0\) meeting \(S\). Remaining \(B,C\) are called residual. For any missed pair of different colors, every square of the third color meets one or both. In particular, fixing one square, every square of the second color missing it meets every square of the third color missing it. Two internally disjoint groups of at least two squares meeting completely across are ordered on perpendicular axes. Indeed, separation of a pair forces every common neighbor across the separating gap and hence forces separation along the other axis. Three against three is impossible since each middle member would be longer than the other, as in Abel's argument [3]. Thus every square meets at least three in some other color.

Each neighbor of \(S\) contains at least one corner of \(S\) by minimality. An extension beyond a side takes a corner of that side. Hence no more than two neighbors in a color extend in a direction, and a square missing \(S\) meets at most two of them. Three neighbors of one color cannot be totally separated along one axis, since \(S\) would span the middle one. Thus they cannot all meet two common disjoint targets. In particular an \(a\) missing all three neighbors in one color meets both opposite residuals when there are two, and at least two opposite neighbors when there are three of them. A residual is called universal when it hits all four \(a\).

We also use the following consequence throughout. Every \(a\) hits a neighbor of \(S\). Otherwise all members of \(B_0\) would hit all members of \(C_0\). When both counts are at least two and one is three this is impossible by the common-target argument. We use this observation only for these counts.

\lead{Counting meetings}For edge counts the graph between two colors is planar. At a crossing of two independent straight center segments the sum of the two same-color distances in the maximum norm is at most the sum of the two segment lengths, by routing via the crossing. Yet the former is at least the sum of four half-sides and the latter strictly smaller. Centers may be taken in general position in the initial perturbation. Hence the bipartite bound \(2v - 4\) applies for \(v \ge  3\).

Order the two counts at \(S\) as \(p \ge  q\) by interchanging \(B\) and \(C\). The corner and degree arguments leave just \(p = 4\) or \(p = 3\). We dispose of degree four in Section 2. Section 3 reduces degree three to two configurations. Section 4 handles the remaining (3,2) placement. Sections 5 through 8 handle (3,3) according to the projections of \(S\) on two gaps. Letters for individual squares are local to a case.

\sect{2}{Four neighbors of one color}

Assume four \(B\) meet \(S\). Each contains a separate corner of \(S\). Write \(P\) for the last \(B\), \(q\) for the \(C\) count at \(S\) and \(R\) for the other \(5 - q\) squares of \(C\). Every \(R\) meets \(P\). Each \(a\) in \(A\) except \(S\) is beyond at least one side of \(S\). A neighbor of \(S\) extending above \(S\) contains a top corner, by side length, and similarly in every direction. Thus a square above \(S\) can meet only the top two \(B\) neighbors. If it meets both it reaches into the \(x\) range of \(S\) and is above only, since those two \(B\) are \(x\)-separated and their gap lies inside \(S\)'s \(x\) range.

At most one of a family of disjoint squares above \(S\) can meet three specified internally disjoint squares that include the two top-corner neighbors of a given color. Two such upper squares would be vertically separated, the three prescribed squares horizontally separated. The middle one is shorter than either upper square. It cannot contain a top corner of \(S\) because it would span the nearer upper square's height to reach the farther. But if the extremes contain the corners, the middle cannot fit in their gap, whose width is less than the side of \(S\). Rotate this argument as needed.

If an \(a\) misses a member of \(R\), here denoted \(c\), the pair covers all four \(B\) neighbors by opposite pairs of corners. Their respective sides are opposite. There is at most one missed \(c\) on a given side, since it meets \(P\) and that \(B\) pair. Hence \(a\) misses at most one \(R\). Call any \(c\) so missed active.

\lead{The endpoint counts}The case \(q = 4\) is impossible. Pick any other \(a\) in \(A\), say above \(S\) after rotation. Both \(B\) squares containing bottom corners and both \(C\) squares containing bottom corners miss \(a\), since there is just one square per corner in either color. Within each pair the squares are horizontally separated as they cross the same \(y\) level. All across-pair meetings are forced, contradicting perpendicularity.

More generally, for any side beyond which an \(a\) lies, at most one \(C\) neighbor of \(S\) can fail to extend beyond that side. Otherwise two such \(C\) contain the two opposite corners, again making two parallel pairs with the \(B\) at those corners. At \(q = 3\) this forces two \(C\) neighbors extending beyond any side used by an \(a\). The neighbors may occupy more than one corner apiece, so the condition applies to the actual extensions.

Put \(r = 5 - q\). Counting between the four \(a\) and \(R\) gives \(4(r - 1) \le  2(4 + r) - 4\), or \(r \le  4\). This excludes \(q = 0\). At \(q = 1\) the bound is tight and each of the four \(a\) meets exactly three \(R\). Each \(a\) therefore has a well-defined side, determined by its two \(B\) corner contacts.

If the four \(a\) use all four sides then the missed \(R\) also occupy all four sides. The sole \(B\) square \(P\) missing \(S\) meets all \(R\). It must span \(S\) in \(x\) to reach both the left and right \(R\), and in \(y\) to reach both the bottom and top \(R\). This is impossible.

Thus two \(a\) are on the same side, say top. They miss the same bottom \(c\) and meet the same other three \(R\). No third \(a\) can do so by the three-against-three exclusion. The two top \(a\) meet the top \(B\) pair and hence are vertically separated. The three \(R\) they meet are horizontally ordered. Their middle square \(M\) is shorter than either top \(a\), since both top \(a\) span the entire \(x\) interval of \(M\). Because \(M\) reaches the higher top \(a\), its bottom edge is strictly above the bottom edge of the lower top \(a\).

Each of the two remaining \(a\) meets \(c\) below \(S\) and at least two of the three horizontally ordered \(R\). Sharing those two with the lower top \(a\) forces vertical separation from that \(a\). Because it reaches below \(S\), it lies wholly below the lower top \(a\) and misses \(M\). Thus both remaining \(a\) are bottom squares and \(M\) is a top square.

The two outer \(R\) of the ordered triple meet all four \(a\), so they span \(S\) in \(y\). They miss \(S\), hence each lies wholly left or wholly right of \(S\). As \(M\) reaches into the \(x\) range of \(S\) by touching both top \(B\), the two outer \(R\) lie on opposite sides. Now \(P\) meets both of these and also \(M\) and \(c\), again forcing it to span \(S\) in both coordinates. This contradiction excludes (4,1).

\lead{No two members miss the same residual square}Suppose \(N,F\) above \(S\) miss the same bottom \(D\) in \(R\). They are ordered nearer and farther since both meet the horizontally separated top \(B\). Both top \(B\) are longer than \(N\), reaching \(F\) from \(S\). \(N\)'s \(x\) interval lies strictly between their outer edges. \(P\) cannot meet \(N\), for \(P\) reaches \(D\) below \(S\) and cannot fit horizontally between the top \(B\) in a gap narrower than \(S\).

For \(q = 2\) both \(N,F\) meet the two remaining \(R\). Call them \(L,H\) in horizontal order. \(P\) meets both, hence overlaps \(N\) in \(x\) across their gap. It therefore overlaps a top \(B\) in \(x\) and ends below the top of \(S\). Thus \(L,H\) extend from below the top of \(S\) to \(F\). They avoid \(S\) and must flank \(S\). Indeed if both were on one side the nearer would fit inside \(N\) in \(x\), yet span \(N\) in \(y\). \(P\) then spans \(S\) in \(x\) and lies below \(S\). Both \(L,H\) span \(S\) in \(y\). The two \(C\) neighbors of \(S\) lie between \(L,H\), shorter than \(N\). Neither can reach \(F\) from \(S\), so \(F\) meets only two of each color, impossible.

For \(q = 3\) write \(X\) for the other residual. \(N\) must meet \(X\) and both top \(C\) neighbors since it misses \(P\) and \(D\). \(F\) cannot also meet those three by the preceding three-contact argument. It thus meets \(P\) and misses a top \(C\) neighbor \(M\). \(P\) spans \(S\) vertically and lies laterally, say right of \(S\) and both right \(B\). \(M\) meets both bottom \(B\) because \(F\) misses them. The third \(C\) neighbor \(J\) cannot reach \(N\) and so meets \(P\) and both bottom \(B\). Its \(x\) interval strictly contains that of the bottom-right \(B\), making \(J\) longer. \(J\) is below \(M\) since both cross the bottom \(B\) gap and \(M\) reaches \(N\). Its upper edge lies below that of the bottom-right \(B\) which \(M\) meets. Hence \(J\)'s lower edge is below that \(B\)'s lower edge. But \(D\) is below \(J\), since both reach from the bottom \(B\) gap to \(P\) and \(J\) meets \(S\). \(D\) cannot meet the bottom-right \(B\), a contradiction.

\lead{Three residual \(C\)}At \(q = 2\) the misses now form a matching of size at least two, since at most two \(a\) can meet all three \(R\). If exactly two, both remaining \(a\) meet all \(R\). Order these two horizontally and \(R\) vertically. The middle \(R\) is shorter than either of these \(a\). Any third \(a\) meeting the middle and another \(R\) must be horizontally between those two \(a\). It is \(x\)-separated from each by their two shared \(R\), and the middle \(R\) cannot span either \(a\).

The two active sides are top and bottom or, after reflection, top and left, since \(R\) share a vertical cut. The bottom misser of the active top meets both other \(R\) below \(S\). In the first case the middle \(R\) also reaches a top misser above \(S\), so it is lateral. In the second case the left active member is middle, since it meets the \(y\) range of \(S\) and the other non-top member extends below \(S\). Take the middle on the left. The bottom misser reaches from it into the \(x\) range of \(S\). Both \(a\) meeting all \(R\) must be to the left of that misser since each is \(x\)-separated from it and meets the middle. This contradicts betweenness.

If three misses, choose top \(T\), bottom \(D\) and right \(X\) active. The opposite missers are \(V\) below, \(U\) above and \(W\) left. The remaining \(a\) is \(F\). \(X\) spans \(S\) vertically as it meets \(U,V\). \(P\) spans \(S\) vertically as it meets \(T,D\) and must be right to hit \(X\). It starts beyond the right \(B\), while \(X\) begins before \(P\) since it hits both right \(B\). Thus \(T,D\) both overlap \(X\) in \(x\) on their way from \(W\) to \(P\). \(R\) is vertically ordered \(D,X,T\). \(F\) meets all and must lie right of \(U\) by sharing \(T,X\) with \(U\) and meeting \(X\) while \(U\) reaches into \(S\)'s \(x\) range. It starts beyond the left edge of \(X\). Both \(C\) neighbors of \(S\) end before \(X\) begins by \(y\) overlap. Each misses \(F\) and \(P\), forcing both to hit \(W\) and the left \(B\) pair. Both reach left from \(S\) and are \(y\)-separated. They cannot both hit the \(y\)-separated left \(B\) pair.

\lead{Two residual \(C\)}At \(q = 3\) at least two \(a\) meet both \(R\). Call these full. Order \(R\) vertically and full \(a\) horizontally. A side beyond which any \(a\) lies requires two \(C\) neighbors extending on that side. Otherwise two \(C\) and two \(B\) containing the opposite corners would all miss \(a\), impossible by parallel separation. Thus at most three sides are used, since three \(C\) neighbors cover at most four corners and have at most seven side extensions in total.

If three or more full \(a\) exist, choose an interior one \(M\). Both \(R\) are longer than \(M\) and span its \(x\) interval. If \(M\) overlaps \(S\) in \(x\), say above \(S\), both \(R\) are above \(S\). \(M\) must hit one of the two top \(C\) neighbors, since the latter cannot both hit the bottom \(B\) pair. Such a neighbor lies below the lower \(R\). Then \(M\) spans that \(R\), impossible. Otherwise take \(M\) to the left. There is another full \(a\) farther left. One of the two \(C\) neighbors extending left must reach both, since if each misses either it must meet both right \(B\), impossible for both. That \(C\) neighbor spans \(M\) in \(x\), so is longer than \(M\). It lies between the \(R\) or externally in \(y\). In the first case \(M\) spans its height and in the second \(M\) spans one \(R\), both impossible.

If exactly two are full, both \(R\) are active. By reflection they are top and bottom or top and left. In the first case the full pair are lateral and cannot use both sides as that uses four sides. In the second they must both be left. Indeed they reach top and left \(R\), so can only be above or left. If one is above and one left that uses four sides with the bottom and right missers. If both are above, the farther left one is also left of \(S\) as both reach the left \(R\). Again four sides are used. So in both cases they lie on the same lateral side. One \(C\) neighbor extending that way meets both by the preceding argument. This neighbor is longer than the nearer full \(a\). Yet it must lie between the two \(R\) in \(y\). The top \(R\) is above \(S\), and the lower \(R\) extends below \(S\) because it meets the bottom misser. This contradicts the nearer full \(a\) spanning the gap. All degree-four cases are excluded.

\sect{3}{Three neighbors of one color}

In a five-square counterexample let \(S\) be a smallest member of \(A\), meeting three \(B\) denoted \(B_0\) and \(q \le  3\) \(C\) denoted \(C_0\). Order the two residual \(B\) horizontally as \(L,H\), with open gap \(G\) of width \(g\). The \(r = 5 - q\) residual \(C\), called \(R\), meet both and are ordered vertically. Write \(a\) for any of the four remaining \(A\). An \(a\) misses at least one \(B_0\) and any residual \(C\) can meet at most two \(B_0\), by the corner property. Therefore any \(a\) missing all \(B_0\) meets all \(R\).

Every \(R\) spans \(G\) and is longer than \(g\). For \(r \ge  3\) all middle \(R\) are covered in \(y\) by both \(L,H\). Any \(b\) in \(B_0\) meeting a middle \(R\) is therefore confined horizontally to \(G\). If \(S\) does not overlap \(G\) in \(x\), only the two extreme \(R\) can meet \(B_0\). If \(S\) overlaps \(G\) in \(x\), it lies in \(y\) outside all \(R\) or between consecutive ones. In the latter case every \(b\) is confined to \(G\) and can reach only the two adjacent \(R\), being too short to span any \(R\). In the exterior case only the nearest \(R\) is possible. A \(b\) reaching a middle \(R\) would be confined to \(G\) and span the nearest. One reaching the opposite extreme would also avoid both columns in \(x\) since it spans a middle \(R\) in \(y\). But \(S\) overlaps \(G\) and is shorter than either column, so a \(b\) meeting \(S\) and avoiding both columns in \(x\) lies in \(G\) as well. In all cases at most two \(R\) meet any of \(B_0\).

Call an \(R\) universal when it meets all four \(a\). Every \(R\) avoiding \(B_0\) is universal since each \(a\) misses some \(B_0\). At most two \(R\) are universal by the three-against-three obstruction. Thus \(r \le  4\), excluding \(q = 0\).

Call a residual row untouched if it avoids all of \(B_0\). This implies universality. We will need the avoidance itself in the next argument.

\lead{No two consecutive untouched rows}Suppose two consecutive \(R\), say \(U,V\) in increasing \(y\) order, are untouched, and another \(R\), \(D\), lies below them. The upper case follows by reflection. The four \(a\) are horizontally ordered. Both interior \(a\) lie in the \(x\) spans of \(U,V\) and are shorter than either of them. They meet both, so neither can extend past their outer \(y\) edges. In particular \(D\) misses both interior \(a\). Some \(b\) of \(B_0\) misses \(D\). It must meet both interior \(a\) and hence lies in the \(y\) gap between \(U,V\). It is shorter than each interior \(a\), so its \(x\) interval lies strictly between the outer \(x\) edges of the interior pair. As \(S\) hits \(b\), it overlaps both \(U,V\) in \(x\) and lies in their \(y\) gap. Avoiding both interior \(a\), it must lie horizontally between them. Thus \(S\) is inside the \(x\) spans of \(U,V\). No member of \(B_0\) can reach \(D\) from \(S\) over \(U\)'s full \(y\) interval while avoiding \(U\). But \(D\) misses an interior \(a\) and must meet some \(B_0\). Contradiction.

\lead{One neighbor in the second color}With four \(R\), exactly two avoid \(B_0\). If \(S\) misses \(G\) in \(x\) they are the two middle \(R\), excluded by the preceding argument. Otherwise \(S\) must be between two consecutive \(R\), since in the exterior case at least three would avoid \(B_0\). If the two touched \(R\) are at one end, the untouched pair is consecutive. The only possibility is two touched middle \(R\) with both outer \(R\) untouched. Each \(a\) then spans the middle \(R\) in \(y\). If it reaches \(G\) it hits both middle \(R\), and otherwise it misses \(B_0\) and also hits both. This forces all \(R\) universal, impossible.

\lead{Two neighbors in the second color}Order the three rows as \(D,M,T\) from bottom to top. Suppose \(S\) overlaps \(G\) in \(x\). In an exterior position in \(y\) the two farther rows are consecutive and untouched. In an interior position we may reflect to place \(S\) between \(D\) and \(M\). Write \(G = (r,u)\), with \(r\) the right edge of \(L\) and \(u\) the left edge of \(H\). Here \(r\) names an endpoint, no longer the number of rows.

Both columns span the vertical gap from \(D\) to \(M\). Since \(S\) misses both columns, its \(x\) interval lies inside \(G\). Every \(b\) overlaps both columns in \(y\) where it meets \(S\) and must also lie horizontally inside \(G\). Thus each \(b\) is shorter than \(g\). It meets \(S\) below \(M\), so its top is below \(M\)'s top. In particular none hits \(T\). Every \(c\) overlaps \(D\) and \(M\) in \(x\) where it meets \(S\), and avoids them, so it lies vertically between \(D\) and \(M\).

Any square missing \(S\) hits at most two \(b\). Indeed a separating side of \(S\) must be passed by every \(b\) hitting that square. Each such \(b\) contains a corner on this side by minimality of \(S\). In particular every \(a\) misses some \(b\), hence hits \(T\). If it hits any \(b\) it overlaps \(G\) in \(x\) and reaches from below \(M\)'s top to \(T\), so hits \(M\). If it misses every \(b\), it also hits \(M\) since \(M\) misses at least one \(b\). We have proved every \(a\) hits both \(M\) and \(T\), while allowing \(M\) to hit \(b\).

\lead{The two interior members}All four \(a\) span the vertical gap between \(M\) and \(T\), hence have disjoint \(x\) intervals. Order them as \(X,N,F,Y\). Since \(M\) hits \(X\) and \(Y\), the \(x\) intervals of \(N,F\) lie strictly inside \(M\)'s. Thus each has side less than \(M\)'s. Each reaches \(T\) above \(M\)'s top, so each starts above \(M\)'s bottom. Both therefore miss \(D\) and both \(c\).

\(D\) misses at least one \(b\). Fix such a \(b\). Since \(N,F\) both miss \(D\), this same \(b\) must hit both \(N\) and \(F\). Thus both their \(x\) intervals overlap \(G\). In particular \(N\) ends before \(F\) starts, which is before \(u\), and \(F\) starts after \(N\) ends, which is after \(r\). Hence \(N\) misses \(H\) and \(F\) misses \(L\).

Every \(c\) misses \(N\) and \(F\). From the missed pairs (\(N,H\)) and (\(F,L\)) each \(c\) therefore hits both \(H\) and \(L\). Both \(c\) span \(G\), both have side greater than \(g\), and they are vertically separated. Name them \(W\) below \(Z\). Their entire \(y\) intervals are between \(D\) and \(M\).

\lead{Contradiction}Consider any \(b\) missing even one of \(N,F\). That missed member misses \(D,W,Z\), so this \(b\) must hit all three. Reaching from \(D\) to \(Z\) spans the full \(y\) interval of \(W\). Thus the side of \(b\) is greater than the side of \(W\), which exceeds \(g\). But \(b\) is shorter than \(g\).

Consequently all three \(b\) hit both \(N\) and \(F\). They overlap horizontally across the \(N\)-to-\(F\) gap, so they are vertically separated. \(S\) hits the lowest and highest and thus spans the middle \(b\) in \(y\). This contradicts minimality of \(S\).

\lead{Outside the horizontal gap}It follows that \(S\) misses \(G\) in \(x\). Thus \(M\) is untouched. Both \(D\) and \(T\) meet members of \(B_0\), since otherwise two consecutive rows would be untouched. \(S\)'s \(x\) interval cannot be contained in \(M\)'s, as then it would lie entirely above or below \(M\) and a \(b\) reaching the opposite extreme would cross \(M\).

Nor can \(S\)'s \(y\) interval be contained in \(M\)'s. Otherwise assume \(S\) on the left. It also lies left of \(L\), since both columns span \(M\) in \(y\). All \(B_0\) lie to the left of both \(M\) and \(L\), and both \(C_0\) lie left of \(M\), by \(y\) overlap. Each \(a\) meets a member of \(B_0\) or \(C_0\). If it misses all five, both \(C_0\) must meet all three \(B_0\). This would force three \(B_0\) separated along a single axis, impossible since \(S\) would span their middle interval. Therefore all \(a\) cross \(M\)'s left edge and are vertically ordered.

An \(a\) reaching \(H\) is longer than \(M\). Indeed, if it reaches \(B_0\) as well it spans \(L\), itself longer than \(M\). Otherwise it meets \(D,T\) and spans \(M\). Neither interior \(a\) can do this because \(M\) covers their \(y\) intervals. Both interior \(a\) therefore hit both \(C_0\) which miss \(H\). These \(C_0\) are horizontally separated. Both interior \(a\) span the nearer \(C_0\) in \(x\) on their way to \(M\) and are thus longer than that \(C_0\). \(S\) and both interior \(a\) meet both \(C_0\) and are vertically ordered. \(S\) has to be between the interior \(a\) since otherwise the nearer \(C_0\) spans an interior \(a\). Both interior a miss \(D,T\). Thus each \(b\) of \(B_0\) meets either both interior \(a\) or both \(D,T\), since a miss of each kind gives a rainbow triple. Either way it spans \(S\) vertically and contains two corners of \(S\). Three disjoint \(b\) cannot do this.

\sect{4}{The remaining placement for (3,2)}

After reflection \(S\) protrudes left and above \(M\). Each \(a\) reaches \(M\) through its left or upper edge. Indeed it hits a neighbor of \(S\). No such neighbor can lie entirely below or entirely right of \(M\), since it meets \(S\), whose side is shorter than \(M\), and it avoids \(M\) (for \(b\) by the untouched property, for \(c\) by color).

Take \(M = (0,m) \times  (0,m)\) using interiors. \(S\) has left edge negative and top above \(m\), hence bottom positive and right edge below \(m\) in \(x\). \(L,H\) meet \(D,M,T\) so are longer than \(m\) and contain the \(y\) interval of \(M\). Write \(L\)'s \(x\) interval as \((\ell,r)\) with \(\ell < 0 < r < m\). Write \(u\) for the left edge of \(H\), so \(r < u < m\). A \(b\) in \(B_0\) meeting \(D\) exists. It meets \(L\) in \(y\) since it reaches from \(S\) down to \(D\). It lies to the left of \(L\) since it meets \(S\) to the left of the column gap. Consequently \(S\) starts left of \(\ell\) and \(D\) starts left of \(\ell\). \(D\) reaches past \(u\). In particular \(S\) ends in \(x\) before \(\ell + m < r\). Every one of the four \(a\) meets \(M\), crossing its left edge or its upper edge, or both. Call the list crossing the left edge \(X\). Its members are vertically ordered. A square crossing only the top has its left edge positive. A top-only member means one that crosses the top and does not cross the left edge.

\lead{An interior member of \(X\)}Suppose \(X\) contains at least three. An interior member \(N\) has its \(y\) interval within \((0,m)\), so misses both \(D,T\). Each \(b\) in \(B_0\) either meets \(N\) or meets both \(D,T\). Thus each \(b\) overlaps \(M\) in \(y\) and lies left of \(L\), by disjointness from \(L\) and contact with \(S\). Since not all \(b\) meet \(D\), \(N\) meets at least one \(b\). Its length is less than \(m\), so it cannot reach \(H\) from left of \(L\).

Three \(b\) meeting \(S\) cannot be \(x\)-separated in total by minimality of \(S\). Take a vertically separated pair. The upper \(b\) begins below \(m\) and the lower \(b\) ends above the bottom of \(S\). Their gap lies in both \(M\) and \(S\) in \(y\). Hence \(S\) overlaps \(M\) in \(y\) and lies left of \(L\). The upper \(b\) misses \(D\) and the lower \(b\) misses \(T\). Thus \(N\) meets both, spanning that gap. \(N\) overlaps \(S\) in \(y\), so lies to its right. Both \(b\) reach to the right of \(S\) and contain the two right corners between them. The third \(b\) cannot reach \(N\) and must meet both \(D\) and \(T\). Thus \(T\) starts left of \(\ell\) and reaches past \(u\), so is longer than \(m\).

Both \(C_0\) miss \(H\). Otherwise such a \(c\) reaches from \(S\) left of \(L\) to \(H\), so is longer than \(L\) and overlaps \(M\) and \(T\) in \(x\). Its \(y\) interval cannot fit between \(M\) and \(T\) since \(L\) spans that gap. It cannot lie below \(M\) because \(S\) starts above zero, or above \(T\) because \(S\) overlaps \(M\) in \(y\) and is shorter than \(T\). Consequently both \(C_0\) meet \(N\) by the missed-pair rule and lie left of \(M\) since they overlap \(M\) in \(y\). They are vertically separated as they reach from \(S\) to \(N\) across the horizontal gap.

There cannot be two interior members \(N\) because they would both meet both vertically separated \(C_0\) while separated vertically themselves. A fourth member outside \(X\) would be to the right of the left edge of \(M\) and miss all \(B_0\) and both \(C_0\), impossible by the neighbor observation in Section 1. This excludes every possibility with at least three members of \(X\).

\lead{Exactly two \(b\) meet \(D\)}A top-only \(a\) crosses the top of \(M\) with left edge positive. There are at least two, horizontally separated. Let \(N\) be the leftmost top-only member and \(F\) the rightmost. \(N\) ends before \(m\), has side less than \(m\), and misses \(D\) since it starts in \(y\) above zero. It cannot meet a \(b\) reaching \(D\) since those lie left of \(L\). Every \(b\) missing \(D\) meets \(N\). Such a \(b\) reaches in \(x\) from \(S\) into \(N\), so overlaps \(L\) in \(x\) and lies above \(L\). At least one exists since \(D\) meets at most two \(b\). In particular \(S\) ends above the top of \(L\).

Suppose two \(b\) miss \(D\). They cannot be horizontally separated. Indeed if separated horizontally, both reach from \(S\) to \(N\), so \(S\) and \(N\) overlap in \(x\) across their gap. \(N\) would be below \(S\). That possibility is excluded as follows. Write \(P\) for the \(b\) meeting \(D\), which lies left of \(L\). The two horizontally separated \(b\) above \(L\) overlap in \(y\) across the gap between \(N\) and \(S\). The right one starts inside \(S\) in \(x\), the left one extends from \(S\) into \(N\). Since \(P\) lies left of \(\ell\) and meets \(S\), while the left upper \(b\) reaches positive \(x\), consider their \(x\) intervals. The left upper \(b\) starts to the left of the left edge of \(S\) by minimality, since its right edge lies inside \(S\). Thus it overlaps \(P\) in \(x\). \(P\) reaches \(S\) from below, and this left upper \(b\) reaches \(N\) below \(S\). They overlap in \(y\) as well, a contradiction.

So the two \(b\) missing \(D\) are vertically separated. Every \(a\) missing \(D\) meets both, overlaps \(S\) in \(y\) across their gap and lies right of \(S\) since it meets \(M\). Those \(a\) are \(x\)-separated. There are at least two of them. Indeed at most one \(a\) crossing the left edge of \(M\) can hit \(D\), as any such \(a\) crosses \(y = 0\), and at most one top-only \(a\) can hit \(D\) as it would be longer than \(m\) and cross \(x = m\). The lower of the two \(b\) spans the nearer misser horizontally from \(S\) to the farther misser. Yet the nearer misser spans the lower \(b\) vertically from \(M\) to the upper \(b\), impossible.

Thus two \(b\) meet \(D\). They are horizontally separated, reaching from \(D\) to \(S\), and take the bottom corners of \(S\). Call them \(P,Q\) in that order. \(S\) lies left of \(L\) since \(Q\) contains its bottom right corner. Write \(V\) for the remaining \(b\) above \(L\). It reaches \(N\) from \(S\) and must be above \(Q\) since it crosses \(Q\) in \(x\). In particular the top of \(Q\) lies strictly above the bottom of \(S\) and below the top of \(N\).

\lead{The two \(C\) neighbors}\(N\) and \(F\) are horizontally separated and cannot both meet both \(L\) and \(H\). A \(c\) in \(C_0\) must reach right of \(\ell\), the left edge of \(L\). Otherwise it misses \(N,F\) and \(L,H\), giving a rainbow triple from any missed pair between those two groups. If \(c\) misses any top-only member, it meets both \(P,Q\) since neither can reach a top-only member. Thus \(c\) spans \(Q\) in \(x\), so is longer than \(Q\). It overlaps \(D\) in \(x\) because \(D\) meets \(P\) and extends past \(L\). It lies above \(D\) as it meets \(S\). Since \(Q\) starts below the top of \(D\) and \(c\) meets \(Q\), \(c\) crosses the top of \(Q\). At most one \(c\) can do this while spanning \(Q\) horizontally.

If \(c\) meets every top-only member, it spans \(N\) in \(x\) on the way from \(S\) to \(F\). It lies above \(M\) since it overlaps \(M\) in \(x\) and meets \(S\). Its side exceeds that of \(N\), hence it crosses the top of \(N\). At most one \(c\) can do this while spanning \(N\). Therefore there is exactly one of each type, \(W\) missing some top-only member and \(J\) meeting all of them.

These two overlap in \(x\) since both reach from \(S\) past \(\ell\). \(W\) crosses the top of \(Q\), which lies below the top of \(N\), and \(J\) crosses the latter. Thus \(W\) is below \(J\). \(W\) cannot reach past \(x = 0\). If it did, it would start above \(M\), so its top would exceed \(m\) plus the side of \(Q\). This exceeds the top of \(S\) since \(Q\) reaches \(S\) from below zero and \(S\) is shorter than \(m\). But \(W\) lies below \(J\) which meets \(S\).

\lead{Contradiction}\(W\) misses \(H\) and every top-only \(a\). Thus every top-only \(a\) hits \(H\). In particular \(F\) starts to the right of \(u\), the left edge of \(H\), because \(N\) reaches past \(u\). \(J\) reaches from left of \(L\) to \(F\). It is longer than \(L\) and overlaps \(T\) in \(x\). Above \(M\) it cannot fit below \(T\), since \(L\) spans the intervening gap. Hence \(J\) is above \(T\). Every top-only member spans \(T\) in \(y\) from \(M\) to \(J\). In particular \(T\) is shorter than \(N\) and hence than \(m\). Since \(T\) reaches past \(u\), its left edge lies to the right of \(\ell\). Thus neither \(P\) nor \(Q\) meets \(T\). Every top-only member must therefore meet \(T\). There cannot be three of them as \(T\) would then span the middle one in \(x\), although that one spans \(T\) in \(y\).

The remaining two \(a\) both cross the left edge of \(M\). Call them \(Z,U\) in ascending order. \(Z\) cannot cross the top of \(M\), so misses \(V\) and must meet \(D\). Hence \(U\) misses \(D\), as two vertically separated squares meeting \(M\) cannot both reach \(D\). Thus \(U\) reaches \(V\). Its \(y\) interval overlaps \(S\) since \(V\) is above \(Q\) and \(Q\) ends above the bottom of \(S\), while \(U\) meets \(M\) below the top of \(S\). Consequently \(U\) lies to the right of \(S\) and misses \(P\), whose right edge is inside the \(x\) range of \(S\). Therefore \(U\) meets \(T\). It crosses the top of \(M\), to the left of \(N\). Now \(T\) reaches both \(U\) and \(F\), so spans \(N\) horizontally. \(N\) spans \(T\) vertically. This is impossible.

\sect{5}{The pair (3,3) with \(S\) inside the two gaps}

Return to the columns \(L,H\) with gap \(G\). Now \(D,T\) are the two residual \(C\) in ascending order. Write \(J\) for their open vertical gap, \(g,h\) for the lengths of \(G,J\). Each column \(L,H\) spans \(J\), and each row \(D,T\) spans \(G\). If \(S\) overlaps both gaps in projection it lies in \(G \times  J\) since it misses the columns and rows. Here all \(b\) lie horizontally in \(G\) since they overlap both columns in \(y\). Similarly all \(c\) lie vertically in \(J\).

An \(a\) beyond two adjacent sides of \(S\) could reach at most one neighbor and one residual per color, violating the degree bound. An upper \(a\) misses \(D\). If it missed \(T\) too, each \(b\) missed by it would span \(S\) vertically to reach both rows. At most one can do that. If one does, the other two cover the opposite vertical side separately, so the lower one cannot reach the upper \(a\). If none does the \(a\) must meet three \(b\). Both are impossible. Rotate for the other sides.

Consequently each \(a\) lies beyond just one side of \(S\), overlaps \(S\) in the transverse projection and meets the corresponding residual. On an occupied side at least one color has two neighbors extending that way. Otherwise two neighbors in each color would fail to extend toward \(a\) and must meet completely across colors, although both pairs are separated parallel to the side since they extend the other way.

Suppose two upper \(a\) are horizontally separated. Both miss \(D\). At most one \(b\) misses \(D\), since two such \(b\) would have to meet both upper \(a\) and thus be vertically separated, while both extend above \(S\). Consequently two \(b\) reach \(D\). Both extend below \(S\) so are \(x\)-separated. Each has side longer than \(s\), the side of \(S\), and longer than \(d\), the distance from the top of \(D\) to the bottom of \(S\). Both fit together in \(G\), so \(2s < g\) and \(2d < g\). The left upper \(a\) misses \(H\) and the right upper \(a\) misses \(L\) since each overlaps \(S\) in \(x\). A \(c\) failing to extend above \(S\) exists, misses both and must reach both \(L\) and \(H\). Its side then exceeds \(g\). But it fits vertically from \(D\) to the top of \(S\), of length \(d + s < g\). Contradiction. Rotate with a color exchange where necessary.

It remains to exclude two vertically separated upper \(a\), called \(N\) and \(F\) in ascending order. Both meet \(T\) and miss \(D\). \(F\) lies above the bottom of \(T\) and misses all \(C_0\). It meets \(L\) and \(H\), since neither can hit three \(C_0\) by the corner rule. It meets at least two \(b\), since two missed \(b\) would be disjoint common targets of all three \(c\), excluded in Section 1. Only two \(b\) extend above \(S\). Call these \(P,Q\) from left to right. Each spans \(N\) in \(y\) and is longer than \(N\). The remaining \(b\), called \(K\), meets every \(c\) in \(C_0\). It cannot extend above \(S\), so misses \(N\) and therefore reaches \(D\).

\lead{\(N\) cannot reach a column}If \(N\) reached \(L\) and met \(Q\), it would span \(P\) in \(x\) since \(P\) is confined to \(G\). Thus if \(N\) reaches \(L\), it misses \(Q\). It must also miss \(H\) since its side is less than the side of \(P\), itself less than \(g\). \(Q\) must meet \(D\). As \(Q\) reaches \(F\) above the bottom of \(T\), its side is greater than \(h\). It spans \(S\) vertically and contains the two right corners. \(K\) is to its left since \(K\) meets \(S\), is disjoint from \(Q\) and cannot start to the right of the right edge of \(S\). Some \(c\) does not extend above \(S\), so misses \(N\). It meets \(H\) by the missed-pair rule, and \(K\) as already proved. Thus it spans \(Q\) in \(x\). But it is shorter than \(h\) since it lies in the vertical gap. This contradiction and reflection exclude both columns.

A \(c\) not extending above \(S\) must now meet \(L,H\). It is longer than \(g\). It spans \(S\) in \(x\), contains both bottom corners and lies below the two other \(c\), which contain the top corners separately. Its bottom is above \(D\), whereas \(K\) reaches \(D\) and has side less than \(g\). \(K\) therefore ends below the top of this \(c\) and cannot meet the other two. Contradiction.

Thus each side has exactly one \(a\). The remaining \(A\) are \(U,V,W,E\) above, below, left, right respectively. They meet \(T,D,L,H\) respectively and overlap \(S\) on the transverse axis. For example \(U\) misses \(D\), so meets every \(b\) missing \(D\). Every \(b\) not extending below \(S\) thus meets \(U\). Each \(b\) not extending above \(S\) meets \(D\) because \(U\) cannot meet it. Rotate these rules throughout.

\lead{When adjacent squares would intersect}Call \(V\) external if it lies below \(J\), and define the other directions correspondingly. External \(V\) misses all \(C_0\) and so meets both columns and two \(b\) extending down. Similarly external \(W\) requires two \(c\) extending left. If \(V\) reaches \(L\) and \(W\) reaches \(D\), at least one is external. Otherwise both contain the lower left corner of the gap rectangle. The same applies at every corner.

With three neighbors of one color there are at most two extensions per direction. Each neighbor contains a corner and extends along at least one direction per axis. Two extensions both above and below require a \(b\) spanning a vertical side of \(S\). Likewise two each left and right require a \(c\) spanning a horizontal side. If neither happens, reflect so that just one \(b\) extends down and just one \(c\) extends left. Two \(b\) do not extend down, so they are horizontally separated above \(S\). \(W\) cannot meet both since at most one of these two extends left. Thus \(W\) reaches \(D\). Likewise \(V\) reaches \(L\). Neither can be external, a contradiction.

\lead{A vertical double in \(B\)}By symmetry take \(Q\) spanning the right side of \(S\) in \(B_0\). The two other \(b\) are \(P,K\) at upper left and lower left. They lie left of \(Q\) and are vertically separated. \(P\) reaches \(T\), \(K\) reaches \(D\). \(E\) misses \(P,K\) so reaches both \(D\) and \(T\). \(E\) needs two \(c\) extending right by the occupied-side condition since only \(Q\) extends right.

Suppose \(C_0\) has no horizontal double. The two right \(c\) occupy the upper and lower right corners separately and neither extends left. They reach \(H\) since \(W\) misses them. Thus both \(U\) and \(V\) reach \(L\), as each misses one of these \(c\). \(W\) cannot be external.

If \(Q\) misses \(T\), \(W\) reaches \(T\) and \(U\) must be external. Thus \(P,Q\) reach \(U\), and \(K\) misses \(U\) and meets all \(C_0\). The upper right \(c\) reaches \(H\) from \(K\), so spans \(Q\) horizontally. But \(Q\) reaches above the bottom of \(T\) from below the bottom of \(S\). The upper right \(c\) is confined from the bottom of \(S\) to the bottom of \(T\). Contradiction. Reflection handles \(Q\) missing \(D\). If \(Q\) meets both, its side exceeds \(h\). Its left edge lies inside \(S\) in \(x\), so the distance from the right edge of \(S\) to \(H\) exceeds \(h - s\) for \(s\) the side of \(S\). Both right \(c\) have side greater than \(s\) and \(h - s\), so cannot fit vertically in \(J\).

\lead{Both doubles}Reflect vertically so a \(c\), called \(R\), spans the top side of \(S\). The remaining \(c\) are at bottom left and bottom right and lie below \(R\). The same argument giving \(E\) both \(D\) and \(T\) gives \(U\) both \(L\) and \(H\). Thus \(U\) or \(E\) is external. By reflecting across a diagonal and exchanging \(B,C\) if necessary take \(U\) external. Both \(P,Q\) reach \(U\). \(K\) meets all \(C_0\). The bottom right \(c\) reaches \(H\) since \(W\) misses it. It spans \(Q\) horizontally from \(K\) to \(H\). Therefore \(Q\) cannot reach \(D\), since it covers \(S\) in \(y\) and this \(c\) fits between \(D\) and the top of \(S\). In particular \(V\) cannot be external as it would require \(Q\) to reach it.

\(R\) cannot reach \(H\) either. It meets \(K\), so reaching \(H\) would make it longer than \(Q\). Yet \(Q\) reaches \(U\) from below \(S\), and \(R\) is confined from the bottom of \(S\) to \(T\). Thus \(V\), which misses \(R\), reaches \(H\). \(E\) reaches \(D\), forcing \(E\) external. Then \(R\) would have to reach \(E\) beyond the left edge of \(H\), impossible.

\sect{6}{The exterior strip in the (3,3) case}

Let \(\ell,r\) denote the left and right edges of \(L\), and \(t,v\) the bottom and top of \(T\). We prove an exclusion whenever \(S\) lies left of \(L\), its bottom is above \(D\)'s bottom and its top below \(v\). This includes both complete and partial alignment with \(J\). All reflections and exchanges of axes with colors are available. Every \(c\) ends before \(r\). One reaching \(r\) would span \(L\) horizontally, overlap \(D,T\) in \(x\), and have to fit in \(J\), which is shorter than \(L\). Thus \(H\) misses all \(c\) and must meet every \(a\). Each \(a\) hits a \(c\) or else hits \(L\), so all cross \(G\) and are vertically separated. They overlap \(L\) in \(x\).

\lead{\(S\) contained in \(L\) in \(y\)}All \(b\) then lie left of \(L\). Each \(a\) meeting a \(b\) is longer than \(L\). Suppose two of the four \(a\) lie above \(L\). Call them \(N,F\) in increasing order. Both miss \(D,L\) and each requires two \(b\) or two \(c\) by the degree condition. Thus \(N\) starts before the right edge of \(S\) in \(x\), since either pair reaching \(N\) is horizontally separated and touches \(S\). The right member \(R\) of the pair reaching \(F\) starts inside \(S\) in \(x\) and spans \(N\) in \(y\). If \(R\) is a \(b\), its right edge is left of \(\ell\), while \(N\) reaches past \(r\). Since \(r - \ell\) exceeds the side of \(S\), \(N\) is longer than \(R\), impossible. If the pair reaching \(F\) consists of \(c\), its left member ends inside \(S\) in \(x\) and misses \(L\). It must therefore meet \(N\). Now \(N\) spans \(R\) horizontally since \(R\) ends before \(r\). Again impossible. Reflect for the lower case.

\lead{A common obstruction for the other two cases}Suppose a lower and an upper member of the four a miss \(T\) and \(D\) respectively. Both \(D,T\) must meet some \(b\) and therefore begin left of \(\ell\). Every \(c\) meeting \(L\) then overlaps both \(D,T\) in \(x\) and lies in \(J\) in \(y\). If two such \(c\) miss both the lower and upper \(a\), and these \(a\) lie respectively below and above \(J\), we have a contradiction. Indeed these \(c\) are vertically separated on their way to \(L\). Take a vertically separated pair of \(b\), which exists since a shortest \(S\) cannot meet three horizontally separated \(b\). If either \(b\) meets both \(a\), it spans \(J\) in \(y\). The other \(b\) then misses both \(c\) and at least one of the two \(a\), impossible. Otherwise each \(b\) misses some such \(a\), and both \(b\) meet both \(c\), impossible by parallel separation.

If two a miss \(L\) on opposite sides, use them as the lower and upper \(a\). A \(c\) missing \(L\) must meet both, so spans \(S\) in \(y\) since \(S\) is contained in \(L\) in \(y\). At most one of the three \(c\) can do so since it takes two corners. Thus at least two \(c\) meet \(L\), giving the common obstruction.

If at least three \(a\) meet \(L\), take a middle one \(M\) and its two bracketing members. \(M\) is contained in \(L\) in \(y\) and shorter than \(L\). It misses all \(b\), so meets \(D,T\) and at least two \(c\). \(M\) starts inside \(L\) in \(x\), so these \(c\) meet \(L\). \(M\) spans \(J\), and its two bracketing members lie below and above \(J\). Again the common obstruction applies. This exhausts the four \(a\).

\lead{\(S\) outside \(L\) in at least one \(y\) direction}Reflect to place \(S\)'s top above \(L\)'s. Its bottom is then above \(L\)'s bottom. A \(b\) either lies left of \(L\) or lies above it since it meets \(S\). In particular every \(b\) reaching \(D\) lies left of \(L\). An \(a\) missing \(L\) overlaps \(S\) in \(x\) as it hits a \(c\) not extending right. One below \(L\) is below \(S\). One above \(L\) misses \(D\), since \(L\) reaches \(T\). If this \(a\) were below \(S\), then \(D\) would also be below \(S\). Some \(b\) does not extend below \(S\) and would miss both \(a\) and \(D\), a contradiction. Thus \(a\) is above \(S\), by the overlap in \(x\). In this position the same common obstruction still applies whenever \(D,T\) both start left of \(\ell\) and the two \(c\) are confined to \(J\), since the final separated-pair argument only uses those facts.

Two \(a\) below \(L\) are impossible by the preceding same-side argument reflected, since any \(b\) reaching them is left of \(L\). For two above \(L\), take \(N,F\) as the highest two in ascending order. Both miss \(D,L\) and need a pair in one color. A pair of \(c\) reaching \(F\) is impossible as its left member would miss \(L\) and meet \(N\), making \(N\) span the right one in \(x\) while it spans \(N\) in \(y\).

Thus two \(b\), called \(P,V\) from left to right, meet \(F\). \(V\) spans \(N\) in \(y\) and ends left of \(H\) since it overlaps \(H\) in \(y\) through \(N\). If \(N\) met \(P\) it would span \(V\) in \(x\). Thus \(P\) misses \(N\) and meets \(D\). The third \(b\), \(Q\), misses \(N,F\) since both upper corners are taken. It meets \(D\) as well. \(P\) and \(Q\) lie left of \(L\).

\(N\) must meet two \(c\) extending up. The remaining \(c\), \(W\), misses \(N,F\), so reaches \(L\) and meets \(P,Q\). \(D\) starts left of \(\ell\) since it meets \(P\). Hence \(W\) overlaps \(D\) in \(x\) and lies above it. \(W\) takes a bottom corner of \(S\), so \(S\) starts above \(D\)'s top. This justifies that \(P,Q\) both extend down and are horizontally separated with \(Q\) on the right. \(W\) spans \(Q\) in \(x\) and starts above its bottom, so ends above \(Q\)'s top. The left of the upper \(c\) misses \(L\) and must hit \(F\). The right one misses \(F\) since \(F\) cannot meet a pair of \(c\). It therefore reaches \(L\) and meets \(Q\). But both it and \(W\) extend right, so it lies above \(W\) as it reaches \(N\). It cannot meet \(Q\).

\lead{The common setup}If three \(a\) hit \(L\), an interior one \(M\) lies within \(L\) in \(y\) and is shorter than \(L\). It cannot reach a \(b\) above \(L\) or one left of \(L\), so it meets \(D,T\) and at least two \(c\). Since it starts inside \(L\) in \(x\), both \(c\) meet \(L\). Use the two bracketing \(a\) as \(Z,F\) in ascending order. \(Z\) lies below \(J\) and \(F\) above \(J\). Otherwise the order is \(Z,Y,X,F\) with \(Z\) below \(L\) and \(F\) above \(L\), while \(Y,X\) meet \(L\). Here \(Z,F\) lie below and above \(S\) respectively. At least two \(c\) meet \(L\) since one missing \(L\) must reach \(Z\) and \(F\) and so cover a vertical side of \(S\). At most one can do that.

In both cases \(Z\) misses \(T\), \(F\) misses \(D\). Each misses some \(b\). Thus \(D\) reaches left of \(\ell\), and some \(b\) meets \(T\). The two \(c\) meeting \(L\) are \(y\)-separated as both extend right from \(S\). They lie above \(D\) since they overlap \(D\) in \(x\). In particular they miss \(Z\). If \(T\) starts left of \(\ell\), they are confined to \(J\) and miss \(F\) as well, impossible by the common obstruction proved above. So \(T\) begins right of \(\ell\). A \(b\) meeting \(T\) must lie above \(L\), and must meet both of these \(c\) since it misses \(Z\). Call it \(V\). The upper of the two \(c\), called \(C\), therefore starts above \(L\)'s top, as the lower one meets \(V\). This excludes the case of three \(a\) meeting \(L\), since \(C\) would have to meet \(M\).

\lead{Opposite outer pair}Use \(Z,Y,X,F\). The remaining \(c\), called \(I\), must reach both \(Z,F\) since it cannot reach \(L\), there being at most two right-extending \(c\). In particular \(I\) spans \(S\) vertically and lies to the left of both right \(c\). \(Z\) misses both right \(c\) and has at most two meetings in \(C\)'s color including \(D\). It needs two \(b\) besides \(H\). These two \(b\), \(P,Q\) from left to right, extend below \(S\) and reach \(Z\), hence lie left of \(L\). \(Q\) contains \(S\)'s bottom right corner.

\(V\) reaches \(T\) from \(S\) so overlaps \(Q\) in \(x\) and is above \(Q\). Since \(V\) meets the lower right \(c\), the top of \(Q\) is below the bottom of \(C\). Also \(Y\) ends below the top of \(L\) as \(X\) meets \(L\). Thus \(Y\) misses \(C\) and \(V\). It must meet \(Q\). If \(P\) misses \(C\) as well, \(Y\) meets \(P\), so starts left of \(Q\)'s left edge. If \(P\) meets \(C\), then \(P\) overlaps \(V\) in \(y\) as it reaches from \(Z\) up to \(C\) and \(V\) meets the lower right \(c\). \(P\) must end to the left of \(V\). The right edge of \(I\) lies before the left edge of \(C\), hence before the right edge of \(P\). Thus \(I\) misses \(V\). \(Y\) must reach \(I\) and again starts left of \(Q\). Consequently \(Y\) spans \(Q\) in \(x\). It also starts before the right edge of \(S\) since the left edge of \(Q\) lies inside \(S\). It overlaps \(S\) in \(x\) and ends below the top of \(S\), so lies below \(S\). \(Q\) reaches \(Z\) from \(S\) and spans \(Y\) in \(y\). Impossible.

\sect{7}{Reduction to the outer corner}

If \(S\) meets \(J\) in projection, it is either in \(G \times  J\) as in Section 5 or outside both columns, as both span \(J\). In the latter case its bottom lies above \(D\)'s bottom and its top below \(T\)'s top since it is shorter than each row. Section 6 applies. By symmetry neither projection meets its gap. Reflect to place \(S\) wholly left of \(G\) and above \(J\). Suppose \(S\) ends below \(v\). Its \(y\) interval is inside \(T\) and it must lie left of \(T\). Every \(c\) lies left of \(T\) and ends before \(r\). Again \(H\) is universal and the four \(a\) cross \(G\) in vertical order. Section 6 excludes \(S\) ending left of \(\ell\). Hence \(S\) ends right of \(\ell\) and is wholly above \(L\).

At most one \(b\) reaches \(D\). Such a \(b\) lies left of \(L\) and extends below \(S\), so must take \(S\)'s bottom left corner as \(S\) ends right of \(\ell\). In fact at most one \(b\) can reach below \(L\)'s top from \(S\), for exactly the same reason.

At most one \(a\) misses \(D\). Otherwise two vertically separated such \(a\) meet the same two \(b\) missing \(D\). The \(b\) must be horizontally separated. Each of the two \(a\) overlaps \(S\) in \(x\) across that pair's gap. Neither can be below \(S\) since a \(b\) not extending below \(S\) exists and must meet both. Thus both are above \(S\). The right \(b\) spans the nearer \(a\) in \(y\) and ends before \(H\) since it overlaps \(H\) in \(y\) through that \(a\). The nearer \(a\) reaches \(H\) and the left \(b\), so spans the right \(b\) horizontally, impossible.

Hence at least three \(a\) meet \(D\). All except the highest of those lie below the top of \(D\), so they miss \(T\). Each must hit some \(b\) since \(T\) cannot meet all \(b\). Such a \(b\) reaches below \(L\)'s top, lies left of \(L\) and is unique. Those \(a\) therefore all span \(L\) horizontally. At most one can meet \(L\) as each ends below the top of \(D\), which is below \(L\)'s top, and each is longer than \(L\). At least one lies wholly below \(L\). If a \(b\) reaches \(D\), then \(D\) starts left of \(\ell\). A square \(a\) below \(L\) needs two \(c\) since it can reach at most one \(b\) and misses \(L,T\). But a \(c\) reaching so low passes to the left of \(D\) from \(S\). It must take \(S\)'s bottom left corner. Two are impossible. If no \(b\) reaches \(D\), all four \(a\) meet \(D\), giving at least two \(a\) below \(L\). Both need the pair of \(c\) extending down from \(S\). Both \(c\) end before \(r\). The right \(c\) spans the nearer \(a\) in \(y\) to reach the farther, while the nearer \(a\) spans the right \(c\) horizontally. This too is impossible.

Thus \(S\) ends above \(v\). Reflection across a line of slope minus one and exchange of \(B,C\) give that \(S\) starts left of \(\ell\). In these coordinates the same transformation exchanges \(L\) with \(T\) and \(H\) with \(D\).

\lead{Outer contacts}Any \(c\) reaching \(H\) goes from \(S\) across the \(x\) range of \(T\) at least in part, since \(T\) spans \(G\). Hence it lies above \(T\). Similarly every \(b\) reaching \(D\) lies left of \(L\). If \(T\) begins left of \(\ell\), \(T\) is longer than \(L\) since it reaches \(H\). Thus \(L\) ends below \(v\) as it reaches \(D\). No \(c\) can reach \(L\), since a \(c\) hitting \(L\) then overlaps \(T\) in \(x\) and must be above \(T\). Consequently \(L\) meets every \(a\). Similarly if \(L\) ends above \(v\), \(T\) meets every \(a\). In the remaining arrangement with \(L\) ending below \(v\) and \(T\) starting right of \(\ell\), no \(c\) meets both columns and no \(b\) meets both rows, so every \(a\) meets at least one column and at least one row. For instance if an \(a\) missed both columns, some \(c\) missed by it would have to hit both.

No \(a\) can be left of \(S\). Such an \(a\) misses both columns and would require a \(c\) meeting both, so \(L\) ends above \(v\). Then \(T\) is universal and starts right of \(\ell\), impossible for \(a\) left of \(S\). Similarly no \(a\) lies above \(S\). Every \(a\) is therefore right of \(S\) or below \(S\) or both. Right implies \(H\), since some \(c\) not extending right misses both the \(a\) and \(H\) if the \(a\) misses \(H\). Below implies \(D\) by symmetry.

\lead{When \(S\) ends left of \(\ell\) and starts above \(v\)}Here every right \(a\) also meets \(L\), using a \(c\) not extending right. Every lower \(a\) also meets \(T\). Divide the \(a\) into right only, lower only, and both. At most one is both since it spans both gaps. At most one is right only. All such \(a\) span \(G\) horizontally and overlap \(S\) in \(y\). If \(L\) ends below \(v\), they reach from above \(v\) to \(L\), so overlap one another in \(y\). If \(L\) ends above \(v\), they all meet \(T\) by universality and again cross \(y = v\). Symmetrically at most one is lower only. There is room for only three of the four \(a\).

\sect{8}{The inward projections}

By the preceding paragraph and symmetry \(S\) now ends inside \(L\)'s \(x\) interval and lies above \(L\). Its bottom lies above \(t\).

\lead{At most one \(a\) misses \(D\)}A \(b\) touching \(D\) has to lie left of \(L\). It takes \(S\)'s lower left corner since it reaches below \(S\) and cannot contain the lower right. Thus at least two \(b\) miss \(D\). If two a miss \(D\), both must lie to the right of \(S\) and hit both of these \(b\). The latter extend right and are vertically separated, so the \(a\) are horizontally separated. Call the \(a\) \(N\) and \(F\) from left to right. Both hit \(H\). The two \(b\) reach from \(S\) across \(N\) to \(F\). Since \(F\) starts beyond \(H\)'s left edge they overlap \(H\) in \(x\). They cannot be below \(H\) since they meet \(S\) above \(t\) and \(H\) reaches below \(t\). Thus they lie above \(H\). But \(N\) reaches from \(H\) to the upper \(b\), spanning the lower \(b\) vertically, even though the latter spans \(N\) horizontally. Contradiction.

\lead{When the bottom of \(S\) lies inside \(T\) in \(y\)}In this case \(S\) lies left of \(T\). The left edge of \(T\) is between the right edge of \(S\) and \(r\). The top of \(L\) is between \(t\) and the bottom of \(S\). Thus the placement is symmetric under reflection \((x,y) \mapsto  (-y,-x)\) with an exchange of the two other colors.

We claim that at least three \(a\) hit \(D\) and \(L\) together. If all those hitting \(D\) also hit \(L\), the count is immediate.

Otherwise fix \(R\) among the \(a\) meeting \(D\) and missing \(L\). Some \(c\) does not extend below \(S\) and hence misses \(L\), so must meet \(R\). Thus \(R\) cannot be below \(S\). It is right of \(S\) and hits \(H\). A \(b\) not extending right misses \(R\) and \(T\), forcing \(R\) to meet \(T\). Now \(R\) hits both \(D\) and \(T\) and therefore overlaps \(L\) in \(y\) through \(J\). Since \(R\) hits \(H\) but misses \(L\), its left edge is right of \(r\).

Any \(c\) meeting \(R\) therefore crosses the left edge of \(T\) from \(S\). Such a \(c\) must lie above \(T\), since it meets \(S\) above \(t\) and is disjoint from \(T\). It extends right of \(S\) and starts above \(S\)'s bottom, so by minimality it contains the top right corner of \(S\). There is exactly one such \(c\), since one was already forced. The other two miss \(R\) and must hit \(L\). They cross the bottom edge of \(S\) and are horizontally separated. Both reach right of \(\ell\), so the right one starts right of \(\ell\).

A \(b\) left of \(L\) would miss \(R\) and would have to meet both of those two \(c\), which is impossible for the right one. Hence no \(b\) is left of \(L\). In particular every \(b\) misses \(D\). If an \(a\) missed \(D\), it would have to meet all three \(b\), impossible since it misses \(S\) and can reach only the at most two \(b\) extending past a separating side. All four \(a\) therefore hit \(D\) in this branch.

Consequently every \(a\) missing \(L\) satisfies the argument for \(R\). Each reaches \(T\) from \(D\), and reaches a \(c\) above \(T\), so spans \(T\) vertically. Its left edge is right of \(r\), hence strictly inside \(T\)'s \(x\) interval since it hits \(T\). Its side exceeds \(T\)'s, so it crosses \(T\)'s right edge as well. Two such \(a\) would intersect in their interiors. At most one misses \(L\), proving the simultaneous count in this branch too.

Apply the proved statement to the image under \((x,y) \mapsto  (-y,-x)\), exchanging \(B\) and \(C\). The new \(L,H,D,T\) are the images of \(T,D,H,L\) respectively. The right and lower alternatives exchange, as do the two inward projections. Thus at least three \(a\) hit \(H\) and \(T\) together. Among four \(a\) at least two belong to both triples. Each of these contains the nonempty open rectangle \(G \times  J\), contrary to disjoint interiors.

\lead{\(S\) starts above \(v\)}Here any \(a\) below \(S\) meets \(T\) because a \(b\) not extending down misses both \(T\) and that \(a\). Every \(a\) meeting \(D\) spans \(J\) since it either reaches \(T\) or overlaps \(S\) in \(y\). Thus three or four \(a\) span \(J\) and are horizontally separated. Write \(p\) for \(T\)'s left edge.

Whenever three of these \(a\) meet \(T\) as well, take their middle member \(M\). It lies inside \(T\) in \(x\) and is shorter than \(T\). Since it reaches \(D\), it ends below \(T\)'s top. A \(c\) touching \(S\) from above \(T\) cannot reach \(M\). Indeed if its \(x\) projection meets \(M\) and hence \(T\), it stays above \(T\). So \(M\) misses every \(c\). It must meet \(L,H\) and two \(b\), since neither column can meet three \(c\) and two missed \(b\) would be disjoint common targets of the three \(c\) (Section 1). The remaining \(b\) meets every \(c\). A member of this triple to the right of \(M\) misses \(L\), since \(M\) spans \(G\).

If any \(a\) misses \(D\), a \(b\) reaches \(D\) and thus lies left of \(L\). It misses \(T\) unless \(T\) starts left of \(\ell\). If \(T\) starts left of \(\ell\), \(L\) is universal by Section 7. Then any \(a\) missing \(T\) must lie to the right of \(S\) since \(a\) below \(S\) meets \(T\). Such a right \(a\) also meets \(H\), reaches from \(S\)'s \(y\) interval to \(L\) below the top of \(T\), and spans \(G\) in \(x\). It necessarily hits \(T\), impossible. So all \(a\) hit \(T\) in that case, and the interior-member observation contradicts universality of \(L\).

Thus \(p\) is right of \(\ell\). The \(b\) reaching \(D\) then misses \(T\). Every \(a\) missing \(T\) must hit it, which is impossible since that \(a\) would be right of \(S\). So \(T\) is again universal. Apply the interior-member observation to three \(a\) reaching \(D\). The \(b\) reaching \(D\) misses \(M\) since \(M\) starts inside \(T\) and hence right of \(\ell\). It must meet all \(c\). But the member right of \(M\) misses \(L\) and starts beyond \(H\)'s left edge. Every \(c\) must meet that member or \(L\). Thus all \(c\) reach from left of \(\ell\) across the line \(x = \ell\), forcing three vertically separated \(c\) touching \(S\). Impossible by minimality.

Hence all four \(a\) reach \(D\) and span \(J\). If all four reach \(T\), both interior members span \(G\), impossible. Some \(a\) misses \(T\). Such an \(a\) is right of \(S\) by the preceding observation, so hits \(H\). It is not below \(S\) and must overlap \(S\) in \(y\) by Section 7. As it also reaches \(D\), it spans \(T\) in \(y\) and must lie right of \(T\) since it reaches \(H\). In particular it misses \(L\). The rightmost \(a\), \(F\), is one of these missers.

\lead{The far pair}\(F\) meets only \(H,D\) among the residuals and therefore meets a pair of \(b\) or a pair of \(c\). These two neighbors extend right from \(S\) and are vertically separated. Their upper member starts above the bottom of \(S\) and hence misses both \(L\) and \(T\). The lower member lies above \(H\) in the \(b\) case and above \(T\) in the \(c\) case. Indeed both \(b\) reach beyond \(H\)'s left edge and cannot lie below \(H\) since they meet \(S\) above the bottom of \(T\). Both \(c\) reach across \(T\) from \(S\) and cannot lie below \(T\). There cannot be another misser of \(T\). Such an \(a\) would lie right of \(T\) between \(S\) and \(F\), would miss \(L\) too and would have to meet the upper member of the pair. The lower member spans this \(a\) in \(x\). Yet this \(a\) reaches \(D\) and the upper member, so spans the lower one in \(y\). Contradiction.

\lead{The last three}Order the \(a\) as \(X,M,R,F\). The first three meet \(T\). By the interior-member argument \(M\) spans \(G\), so \(R\) starts beyond \(H\)'s left edge, to the right of \(S\), and misses \(L\). If two \(c\) reached \(F\), their upper member would miss \(L\) and hence meet \(R\). Their lower member lies above \(T\) and spans \(R\) horizontally, while \(R\) reaches \(D\) and the upper member, impossible. Thus at most one \(c\) meets \(F\). At least two \(c\) meet \(L\).

Since \(F\) misses \(L\), \(L\) cannot be universal, so Section 7 gives \(p > \ell\) where \(p\) is \(T\)'s left edge and \(\ell\) is \(L\)'s left edge. Any \(c\) meeting \(L\) overlaps \(L\) in \(x\) and reaches from \(S\) to \(L\). It cannot be above \(T\) if \(L\) ends below \(T\)'s top. In the event \(L\) ends above \(T\)'s top, \(T\) would be universal by Section 7, contrary to \(F\). Thus \(L\) ends below \(T\)'s top, and any \(c\) reaching \(L\) must lie left of \(T\), as \(L\) is entirely left of \(T\)'s right edge and \(S\) is above \(T\). A \(b\) not extending to the right of \(S\) exists. It misses \(F\) and so reaches \(T\), which forces \(p\) strictly before the right edge of \(S\). Now the two \(c\) reaching \(L\) both extend below \(S\) and are horizontally separated. The right one starts inside \(S\) in \(x\) yet ends before \(p\), itself before the right edge of \(S\). Its side is strictly smaller than \(S\)'s. Contradiction.

This exhausts the ordered degrees and the placements of a smallest square. Thus five always suffice. Together with the example in Section 1 this proves the theorem.\fin

The result concerns the selection parameter. It does not assert that a corresponding sufficient number of pieces for a land-division guarantee is necessary.
\par\addvspace{8pt}
\begingroup\small
\lead{Contributions}Joshua Wicoff directed the research. OpenAI GPT Astra generated the mathematical arguments, internal checks and manuscript. The proofs have not been independently verified by a human.
\par\addvspace{4pt}\lead{References}
\refitem{1}E. Elkind, E. Segal-Halevi and W. Suksompong. \href{https://arxiv.org/abs/2105.06669v3}{Keep Your Distance: Land Division with Separation}. arXiv:2105.06669v3 (2023), Section 5, especially Question 5.5.
\refitem{2}Henry. Answer to \href{https://math.stackexchange.com/questions/648805/two-color-square-arrangement}{Two-color square arrangement}. Mathematics Stack Exchange, 23 January 2014.
\refitem{3}Abel. Answer to \href{https://math.stackexchange.com/a/412881}{Choosing disjoint representatives from two sets of squares}. Mathematics Stack Exchange, 6 June 2013.
\par\endgroup
\end{document}